\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,top=0.85in,bottom=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={Proof of the Moyal--Perry conjecture on the stability of matching queues}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{connectingstep}{Connecting step}

\title{Proof of the Moyal--Perry conjecture\\on the stability of matching queues}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
In a matching queue, items arrive in finitely many classes, each with its own independent Poisson process of positive rate. Each arrival leaves immediately with a compatible waiting item chosen by the policy, or waits if there is none. Stability requires every nonempty set of mutually incompatible classes to have a lower total arrival rate than the classes compatible with at least one of them. We prove the conjecture of Moyal and Perry that among finite connected nonbipartite graphs, exactly the complete multipartite graphs with at least three parts guarantee stability under every admissible policy at all such rates. For every other graph in this domain, we give rates satisfying the inequalities and a priority order under which a queue starting empty never empties again with probability at least $0.0038$. Lean checks both directions at arrival times, and a written argument in Connecting step 1 transfers the result to continuous time.

This work has not yet been reviewed by experts. The proofs, Lean formalization, reviews and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}

Organ transplantation and the assignment of public housing lead to queues in which items wait for a compatible partner \cite{MP17}. Which connected nonbipartite compatibility graphs guarantee stability under every admissible policy whenever the arrival rates satisfy the necessary inequalities?

Let $G=(V,E)$ be a finite connected simple graph. Items of class $i\in V$ arrive in a Poisson process of rate $\lambda_i>0$, independently for different classes. An arriving item of class $i$ leaves together with one waiting item of a class adjacent to $i$ if there is one, and otherwise it waits. An \emph{admissible policy} chooses among the possible classes for the arriving item using only the current numbers of waiting items. The numbers of waiting items then form a continuous-time Markov chain \cite[p.~3392]{MP17}, and the queue is \emph{stable} if this chain is positive recurrent. Write $N(I)$ for the set of vertices with a neighbor in $I$, and $\lambda(I)=\sum_{i\in I}\lambda_i$. Moyal and Perry \cite[Theorems~1 and~2]{MP17} showed that stability requires
\begin{equation}\label{eq:ncond}
\lambda(I)<\lambda(N(I))\qquad\text{for every nonempty independent set } I\subseteq V ,
\end{equation}
that no rates satisfy \eqref{eq:ncond} on a bipartite graph, and that on every other graph matching with the longest queue, breaking ties uniformly, is stable at all rates satisfying \eqref{eq:ncond}.

Mairesse and Moyal \cite{MM16} introduced the discrete-time model and proved the corresponding results there, breaking ties by a fixed order \cite[(12), (17)]{MMv3}.

A graph is \emph{complete multipartite} if its vertices split into parts so that two vertices are adjacent exactly when they belong to different parts. Moyal and Perry \cite{MP17} call such graphs \emph{separable}.

Mairesse and Moyal \cite{MM16} proved stability under every policy at all rates satisfying \eqref{eq:ncond} for complete multipartite graphs with at least three parts, and showed that this fails for a triangle with a pendant edge.

They conjectured that only these multipartite graphs have this guarantee in discrete time \cite[\S6]{MMv1}. Moyal and Perry claimed the full classification in both models in their first preprint \cite[Theorem~3 and Corollary~1]{MPv1}. Their published Theorem~3 \cite{MP17} leaves open the connected nonbipartite graphs with an induced odd cycle of length at least seven and neither an induced five-cycle nor an induced triangle with a pendant edge. Their Conjecture~1 predicts instability for some admissible policy and some rates satisfying \eqref{eq:ncond} on each such graph.

Their method finds the drift of a fluid limit, a deterministic scaling limit of the queue, from the stationary law of an auxiliary Markov chain. On an odd cycle of length $p\ge 7$ that chain has $p-3$ coordinates and is not reversible. Moyal and Perry describe the difficulty of obtaining a general closed form for its stationary law \cite[pp.~3428--3429]{MP17}.

We avoid computing that law by bounding the expected change of a function of the queue over one arrival. Starting empty, let $X_n\in\mathbb{Z}_{\ge0}^V$ be the numbers of waiting items after $n$ arrivals and write $T=\inf\{n\ge1:X_n=0\}$ for the first return time to the empty queue, measured in arrivals. A \emph{priority order} is an ordering of $V$. Its policy matches an arriving item with the first adjacent class that has a waiting item.

\begin{theorem}\label{thm:main}
Let $G=(V,E)$ be a finite simple graph. In both parts, given a positive rate vector $\lambda$, let $X_0=0$ and let the classes of successive arrivals be independent, each equal to $i$ with probability $\lambda_i/\lambda(V)$.
\begin{enumerate}
\item[\textup{(i)}] If $G$ is complete multipartite and $\lambda$ satisfies \eqref{eq:ncond}, then $\mathbb{E}\,T<\infty$, however the possible matches are chosen.
\item[\textup{(ii)}] If $G$ is connected, not bipartite and not complete multipartite, then there are positive rates $\lambda$ satisfying \eqref{eq:ncond} and a priority order of $V$ such that
\[
\Pr(T<\infty)\le 1-\tfrac{128}{770}\Bigl(1-\bigl(\tfrac{255}{256}\bigr)^{6}\Bigr)<0.9962 .
\]
\end{enumerate}
\end{theorem}

Part (i) is known \cite{MM16}. Part (ii) covers the open cases of \cite{MP17} with a uniform bound. Section~3 derives the bound from a one-step estimate on at most six vertices and a count of all other waiting items.

For continuous time we use two results of Moyal and Perry.

\begin{proposition}[Uniformization {\cite{MP17}}]\label{prop:uniformization}
On a finite connected graph fix an admissible policy and independent Poisson arrivals of positive rates $\lambda_i$. Let $Q(t)$ be the queue counts and $A(t)$ the total number of arrivals by time $t$. Then $Q(t)=X_{A(t)}$, where $X$ uses the same policy and independent arrival classes with probabilities $\lambda_i/\lambda(V)$. The chain $Q$ is positive recurrent if and only if $X$ is.
\end{proposition}

\begin{proposition}[Separable graphs {\cite[Theorem~2(iii)]{MP17}}]\label{prop:separable}
On a finite connected complete multipartite graph with at least three parts, the set of positive rates satisfying \eqref{eq:ncond} is nonempty and every admissible policy is stable at all such rates.
\end{proposition}

\begin{connectingstep}[Continuous-time classification, Moyal and Perry’s Conjecture 1]\label{cor:conjecture}
\textit{Let $G$ be finite, connected and not bipartite. Every admissible policy is stable at all rates satisfying \eqref{eq:ncond} if and only if $G$ is complete multipartite, necessarily with at least three parts.}

\smallskip\noindent\textit{Proof.} A complete multipartite graph here has at least three parts, since one or two parts give a two-coloring. Proposition~\ref{prop:separable} applies. Otherwise take the positive rates satisfying \eqref{eq:ncond} and the order from Theorem~\ref{thm:main}(ii). Restricting the order to each arriving class's neighbors gives an admissible priority policy \cite[p.~3392]{MP17}. Starting empty, $X$ in Proposition~\ref{prop:uniformization} has the same independent arrival law and update rule as in Theorem~\ref{thm:main}(ii). Thus $\Pr(T<\infty)<1$, whereas positive recurrence requires a finite mean return time. By Proposition~\ref{prop:uniformization}, $Q$ is not positive recurrent. $\square$
\end{connectingstep}

\section{Six vertices, rates and a priority order}

To keep a class $a$ waiting in part (ii), we give first priority to a class $c$ that shares a neighbor $b$ with $a$. When both $a$ and $c$ wait, an arriving $b$ takes $c$. An arrival from another neighbor $d$ of $c$ can also remove $c$. We give a potential $H$ a bonus when $c$ waits. While class $a$ has waiting items, the conditional mean of $(255/256)^H$ after the next arrival is at most its current value.

\begin{lemma}\label{lem:six}
Let $G$ be a finite simple graph. If $G$ is connected, not bipartite and not complete multipartite, then it has vertices $a,b,c,d,e,f$, not necessarily distinct, such that $ab,bc,cd,de,ef$ are edges, $ac,ad,fa,fc$ are not edges, $e$ is adjacent to $a$ only if $f=a$, and $e$ is adjacent to $c$ only if $e=b$ and $f=a$.
\end{lemma}

\begin{proof}
Moyal and Perry \cite[Lemma~3(i)]{MP17} show that every connected nonbipartite graph that is not complete multipartite contains an induced odd cycle of length at least five or an induced triangle with a pendant edge. If the cycle has length at least seven, take six consecutive vertices. If it has length five, take its vertices in order and $f=a$. In the last case let $a$ be the pendant vertex, $b$ its neighbor, $c,d$ the other two vertices, $e=b$ and $f=a$.
\end{proof}

We use Comte's weighted-degree construction \cite[Lemma~12, (22)]{C22} to satisfy \eqref{eq:ncond}, choosing three edges to carry extra weight. Fix the vertices of Lemma~\ref{lem:six} and let $m=|E|$. Give every edge weight $1$, then add $128m$ to the weight of each of $ab$, $cd$ and $ef$, twice if two of these are the same edge. Let $\lambda_i$ be the sum of the weights of the edges at $i$. Since each weight is counted at both ends,
\begin{equation}\label{eq:total}
\lambda(V)=2(m+3\cdot128m)=770m .
\end{equation}

\begin{lemma}\label{lem:rates}
Let $G$ be a finite simple graph that is connected and not bipartite, so that every vertex is an end of an edge, and let $a,\dots,f$ be as in Lemma~\ref{lem:six}. Then the rates $\lambda_i$ above are positive and satisfy \eqref{eq:ncond}.
\end{lemma}

\begin{proof}
Let $I$ be nonempty and independent. Every edge that meets $I$ has its other end in $N(I)$, so $\lambda(I)\le\lambda(N(I))$. If equality holds, then every edge that meets $N(I)$ has its other end in $I$. Then $I\cup N(I)$ is closed under taking neighbors, so it is $V$, and every edge joins $I$ to $N(I)$. This contradicts that $G$ is not bipartite.
\end{proof}

List the edges once each as ordered pairs. For the priority order, read $c,d,a,b,e,f$ and then the two ends of each edge in the order written. Keep only the first occurrence of each class. Every class occurs by Lemma~\ref{lem:rates}.

\section{Proof of Theorem~\ref{thm:main}}

For $q\in\mathbb{Z}_{\ge0}^V$ let $U(q)$ be the number of waiting items of classes other than $a,\dots,f$, and put
\[
H(q)=8q_a-q_d+2\cdot\mathbf{1}\{q_c>0\}-8\,U(q),\qquad r=\tfrac{255}{256}.
\]
In a reachable state with $a$ waiting and no $c$ waiting, an arriving $c$ raises $H$ by at least one. It either waits and earns the bonus or removes a waiting item of class $d$ or of a class outside $a,\dots,f$, reducing a penalty.

\begin{lemma}\label{lem:drift}
Let $G$ and $a,\dots,f$ be as in Lemma~\ref{lem:rates}. Use the rates above and scan $c,d,a,b,e,f$ followed by the edge ends in the fixed order of Section~2, skipping repeated classes throughout. Let $q$ be a state with no two adjacent classes waiting and with $q_a>0$, and let $q'$ be the state after the next arrival. Then $\mathbb{E}\,r^{H(q')}\le r^{H(q)}$.
\end{lemma}

\begin{proof}
The edges and nonedges in Lemma~\ref{lem:six} force $a,b,c,d$ to be distinct and $e,f\notin\{c,d\}$. Let $\Delta_i$ be the change of $H$ when an item of class $i$ arrives. One arrival changes one coordinate of $q$ by one, so $\Delta_i\ge-8$ always. An arriving item whose class is already waiting must wait, so $\Delta_a=8$. We claim that the six changes are at least the entries of the following table.
\begin{center}
\begin{tabular}{l|ccccc}
state & $\Delta_a$ & $\Delta_b$ & $\Delta_c$ & $\Delta_d$ & $(\Delta_e,\Delta_f)$\\ \hline
$q_d>0$ & $8$ & $-8$ & $1$ & $-1$ & $(1,0)$\\
$q_c=q_d=0$ & $8$ & $-8$ & $2$ & $-1$ & $(0,0)$ if $f\ne a$, $(-8,8)$ if $f=a$\\
$q_c>0$ & $8$ & $-2$ & $0$ & $-2$ & $(0,0)$ if $f\ne a$, $(-8,8)$ if $f=a$
\end{tabular}
\end{center}
Since $cd$ and $ab$ are edges, $c$ and $d$ are not both waiting, and $b$ is not waiting. If $f\ne a$, then $e\ne a$ as well, since $ef$ is an edge and $fa$ is not, and neither $e$ nor $f$ is adjacent to $a$ or $c$. So $\Delta_e,\Delta_f\ge0$. If $f=a$, then $\Delta_f=\Delta_a=8$ and $\Delta_e\ge-8$.

If $q_d>0$, then by the priority order $c$ and $e$ each remove an item of class $d$, and $d$ waits. If $q_c=q_d=0$, then $c$ either waits, which adds $2$, or removes an item. That item is not of class $a$, $b$, $d$ or $f$, and not of class $e$, since $e$ is adjacent to $c$ only if $e=b$. So it is an outside item, which adds $8$. In the same case $d$ is not adjacent to $a$, so it either waits, which costs $1$, or removes an item, which cannot decrease $H$. If $q_c>0$, then by the priority order $b$ and $d$ each remove an item of class $c$, which costs at most $2$, and $c$ waits. This proves the claim.

Since $r<1$, the table bounds the sum of $r^{\Delta_i}$ over $a,\dots,f$ with multiplicity by the following expressions in row order.
\[
r^8+r^{-8}+2r+r^{-1}+1,\qquad
2(r^8+r^{-8})+r^2+r^{-1},\qquad
2r^8+r^{-8}+2r^{-2}+1,
\]
where we used $2\le r^8+r^{-8}$. Each of these numbers is at most $\frac{6143}{1024}=6-\frac1{1024}$, and $r^{-8}\le\frac{17}{16}$. The added weights make up $128m$ copies of the six arrivals, and the weights $1$ make up $2m$ single arrivals. Hence, by \eqref{eq:total},
\[
770m\cdot\mathbb{E}\,r^{H(q')-H(q)}\le128m\cdot\tfrac{6143}{1024}+2m\cdot\tfrac{17}{16}=770m .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(ii) Condition on a first arrival of class $a$, so $H(X_1)=8$. Let $\tau$ be the first $n\ge1$ with $(X_n)_a=0$. The waiting classes always form an independent set, since an item joins the queue only if it has no waiting neighbor. Before $\tau$, Lemma~\ref{lem:drift} bounds the conditional expectation at the next step given all arrivals so far, since the next class is independent of them. After stopping the value stays fixed. Iterating the bound and using $H(X_\tau)\le2$ on $\{\tau\le n\}$ gives
\[
r^2\Pr(\tau\le n)\le\mathbb{E}\,r^{H(X_{\min(n,\tau)})}\le r^8 .
\]
Letting $n$ increase gives $\Pr(\tau<\infty)\le r^6$. The queue cannot empty before $\tau$. Since the first class is $a$ with probability at least $128m/(770m)$, the unconditional probability of never returning is at least $(128/770)(1-r^6)$, as claimed.

(i) Let $J$ be the part of the first arriving item. Until the queue empties, all waiting items belong to $J$: an arrival outside $J$ is adjacent to all of them and removes one, and an arrival in $J$ waits. So the number of waiting items moves by $\pm1$ in a way that does not depend on the choice of matches, and its mean change per arrival is $-\eta_J$, where $\eta_J=(\lambda(V\setminus J)-\lambda(J))/\lambda(V)$. Here $\eta_J>0$ by \eqref{eq:ncond} with $I=J$. Let $\sigma$ be the number of arrivals needed to empty the queue after the first one. At the $k$th subsequent arrival the stopped count changes only if $\sigma\ge k$, an event determined before that arrival. Summing its expected changes gives
\[
0\le 1-\eta_J\sum_{k=1}^n\Pr(\sigma\ge k\mid J)
=1-\eta_J\,\mathbb{E}[\min(\sigma,n)\mid J].
\]
By monotone convergence $\mathbb{E}[\sigma\mid J]\le\eta_J^{-1}$. Hence $\mathbb{E}\,T\le1+\max_J\eta_J^{-1}<\infty$.
\end{proof}

\newpage
\section{Formal verification}\label{sec:formal}

The Lean~4 package proves Theorem~\ref{thm:main}. In \texttt{Challenge.lean} the graph is a \texttt{SimpleGraph} from Mathlib, and \texttt{NCond} combines positivity of the rates with \eqref{eq:ncond}. The predicate \texttt{Move} requires a match whenever possible, and \texttt{Arrivals} specifies independent classes with the stated law. For (i), \texttt{Challenge.stable} bounds the mean return time for every legal trajectory from the empty state, including randomized choices. For (ii), \texttt{Challenge.unstable} supplies the rates and a list \texttt{order} of all classes and bounds the return probability for every such arrival process. In Mathlib, \texttt{IsCompleteMultipartite} means that nonadjacency is transitive. Its equivalence classes are the parts. A connected complete multipartite graph with at most two parts is bipartite. Lean also assumes that equality of classes and adjacency are decidable, as they are in every finite graph.

Lemmas~\ref{lem:six}, \ref{lem:rates} and~\ref{lem:drift} are \texttt{Challenge.six\_vertices}, \texttt{Tilt.Graph.strict} and \texttt{Tilt.Graph.tilt}. In \texttt{Escape.lean}, a list represents the waiting items. For the edge list of Section~2, \texttt{deck} consists of $128m$ copies of $a,b,c,d,e,f$ followed by the ends of the $m$ listed edges. The count of each class in this list is its rate. The function \texttt{pick} scans $c,d$ and then \texttt{deck} for the first adjacent waiting class. Since $m>0$, keeping first occurrences gives exactly the order in Section~2. In \texttt{Unstable.lean}, listing both orientations doubles all rates without changing arrival probabilities. Deleting the second occurrence of each undirected edge preserves the order of first appearances. Using $r^{H-2}$ multiplies both sides of Lemma~\ref{lem:drift} by $r^{-2}$. The Lean proof of Lemma~\ref{lem:six} does not use \cite{MP17}. The Lean notes list the three standard axioms used. Connecting step~\ref{cor:conjecture} and the two cited propositions it uses to pass to continuous time lie outside Lean. The package and the instructions to build it are at\\
{\small\url{https://github.com/6/clank-lab/tree/matching-queues-v1/results/matching-queues}}

\end{document}